\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=14pt,headsep=9pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{22,57,85}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Equal quantum dimensions and different Hopf link invariants beyond any fixed Casimir degree},
pdfauthor={Mohan Kolli}]{hyperref}
\usepackage{orcidlink}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\sln}{\mathfrak{sl}_N}
\newcommand{\HH}{\mathcal H}
\newcommand{\D}{\mathcal D}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sect}[1]{\section[#1]{\color{ink}#1}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink} Equal quantum dimensions and different Hopf link\\[3pt]
invariants beyond any fixed Casimir degree\par}
\vspace{11pt}
{\large Mohan Kolli\,\orcidlink{0009-0008-0270-2045}}\\[3pt]
{\small\href{mailto:mohan@atemporalmath.org}{\texttt{mohan@atemporalmath.org}}}\\[3pt]
{\small 22 December 2026}
\end{center}

\begin{abstract}
Colour both components of the zero-framed Hopf link by the same irreducible
representation. For every fixed degree bound $d$ we construct two type~A
colours with identical ordinary central characters through degree $d$ and
identical quantum dimensions as functions of the parameter, but different
Hopf values. The rank grows with the bound, and $O(d^4)$ suffices. The
construction uses a reflected sum of two copies of a set of integers whose
low odd moments vanish. After normalization the Hopf value is a
Harish-Chandra--Itzykson--Zuber integral. Its Schur expansion detects the
first missing odd moment, with an explicit constant. For degree four there
are examples in $\mathfrak{sl}_9$ and $\mathfrak{sl}_{10}$.
\end{abstract}

\sect{What can two crossings detect?}
Reddmann \cite{question} asked whether the invariant of a link with $n$
crossings can be recovered from Casimirs of order at most $2n$, allowing
the quantum dimension as well. His first linked example is the Hopf link,
with the same colour on its two components. He leaves open whether the
Casimirs are ordinary or quantum, and we treat both. We consider its full
Reshetikhin--Turaev invariant, with both framings zero and the orientation
convention of L\^e \cite[(1.5)]{Le}.

There are two distinctions to make. First, writing coefficients of a
perturbative expansion in terms of Casimirs, as in the group-factor approach
to knot polynomials \cite{LST}, allows the degrees to increase with the
order of expansion. Here the proposed cutoff would hold for the whole
function. Second, the main result concerns ordinary Casimirs. A colour is a
dominant integral weight $\lambda$ of $\sln$, and its data through degree $d$
consist of the scalars by which every element of
$Z(U(\sln))\cap F_d U(\sln)$ acts on the classical irreducible module.
Here $F_d$ is the filtration by length of products of Lie algebra elements.
The same highest weight labels the quantum representation at generic $q$.
Section~\ref{quantum} treats a different reading with quantum Casimirs.

For a finite set $A$ of integers put $P_j=\sum_{a\in A}a^j$, and for an
integer $b$ put $A\pm bA=\{a\pm bc:a,c\in A\}$. Section~\ref{coords} explains
how a sum-zero set of $N$ integers defines a colour of $\sln$.

\begin{theorem}\label{main}
Let $k\ge3$ be odd and let $A$ be a set of $n$ integers with $P_j=0$ for
every odd $j<k$ and $P_k\ne0$. Take an integer $b>\max A-\min A$. Then
$n\ge k$, and $A+bA$ and $A-bA$ define two colours of $\sln$, $N=n^2$, that
agree on the ordinary data through degree $k-1$ and have the same quantum
dimension. Their equal-colour Hopf invariants at $q=e^t$ first differ in the
coefficient of $t^k$.
\end{theorem}

\begin{theorem}\label{rank}
For every $d\ge1$ there are two colours of $\sln$, for some
$N\le 4(\lceil d/2\rceil^2+1)^2$, that agree on the ordinary data through
degree $d$ and have the same quantum dimension but different equal-colour
Hopf invariants. For $d=2,4,6,8$ one can take $N=(d+1)^2$.
\end{theorem}

Thus no cutoff depending only on the crossing number suffices across
type~A, even allowing arbitrary functions of the indicated data. Growing
rank is unavoidable: the power sums through degree $N$ recover the colour, so
any such pair has $N\ge d+1$. For the proposed cutoff four,
Section~\ref{small} gives examples with $N=9$ and $N=10$.

\sect{Shifted coordinates and the two specializations}\label{coords}
Write $x=\lambda+\rho$ in the standard sum-zero hyperplane, listing its
entries in increasing order. Here $\rho$ is half the sum of the positive
roots, with coordinates $i-(N+1)/2$ in this order. Any $N$ distinct integers,
sorted and then centred by subtracting their mean, give such a tuple:
the consecutive differences after subtracting $\rho$ are nonnegative
integers. Put
\[
 p_j(x)=\sum_i x_i^j,\qquad
 G(x)=\{\!\{x_j-x_i:i<j\}\!\},\qquad
 V(x)=\prod_{i<j}(x_j-x_i).
\]
The Harish--Chandra isomorphism (\cite[Sections 1.7--1.10]{Hum}, and
\cite[Theorem 14.1]{HC} for the filtration)
identifies the ordinary data with evaluations of symmetric polynomials
of degree at most $d$ in the shifted coordinates. By Newton's identities
it suffices to compare the $p_j$ for $1\le j\le d$.

With roots of squared length two, the Weyl formulas
\cite[(1.1)--(1.5)]{Le} for the quantum dimension and the Hopf value read
\begin{align}
 \D_x(q)&=\prod_{i<j}\frac{q^{(x_j-x_i)/2}-q^{-(x_j-x_i)/2}}
                                  {q^{(j-i)/2}-q^{-(j-i)/2}},\label{dim}\\
 \HH_x(e^t)&=\frac{\det(e^{t x_i x_j})_{i,j=1}^N}
                   {\det(e^{t \rho_i \rho_j})_{i,j=1}^N}.\label{Hopf}
\end{align}
Indeed, expansion of the numerator in~\eqref{Hopf} gives the signed
Weyl sum with both arguments equal to $x$. The denominator is the same
sum at $\rho$, nonzero for positive real $t$ by the Weyl denominator formula.
Reversing both index orders has no effect. The opposite orientation of one
component replaces one colour by its dual, which reverses $x$ to $-x$ in one
argument. This changes $t$ to $-t$ in~\eqref{Hopf}, so the choice of
orientation does not affect the results below.

The product~\eqref{dim} depends only on the multiset $G(x)$.
In the language of principal specializations this is the difference
multiset of Paget and Wildon \cite[Theorem 3.4]{PW}. Two finite sets with
identical multisets of signed differences are called \emph{homometric}.
For sets of the same size in the line, this amounts to equality of $G$.
It also implies equality of $V$. The determinant in~\eqref{Hopf} can
distinguish such sets even after many moments have been matched.

\sect{An odd moment in the diagonal alternant}
Let $D=N(N-1)/2$ and define
\[
 F_x(t)=\frac{\prod_{j=0}^{N-1}j!}{t^D V(x)^2}\det(e^{t x_i x_j}).
\]
By the formula of Harish-Chandra \cite{HCi} and Itzykson and Zuber \cite{IZ},
this is the integral of $\exp(t\,\mathrm{tr}(XUXU^*))$ over the unitary group
$U(N)$ with its Haar probability measure, where $X$ is the diagonal matrix
of the $x_i$. Its expansion in Schur polynomials $s_\nu$ is standard. We
include the short proof, since we need the coefficients. A cell in row~$i$
and column~$j$ of a partition $\nu$ has content $j-i$.

\begin{lemma}\label{odd}
$F_x$ extends analytically to zero, and
\[
 F_x(t)=\sum_{\nu}\frac{s_\nu(x)^2}{\prod_{c}(N+c)}\,t^{|\nu|},
\]
where $\nu$ runs over the partitions with at most $N$ rows and $c$ over the
contents of the cells of $\nu$. In particular $F_x(0)=1$, and the coefficient
of $t^r$ is a polynomial in $p_1(x),\ldots,p_r(x)$ for $r\ge1$.
If $k\ge3$ is odd, $k\le N$ and $p_j(x)=0$ for all odd $j<k$, then
\[
 [t^k]F_x(t)=c_{N,k}\,p_k(x)^2,\qquad
 c_{N,k}=\frac1{k^2(k-1)}\left(\frac{(N-k)!}{(N-1)!}
 -\frac{N!}{(N+k-1)!}\right)>0.
\]
\end{lemma}

\begin{proof}
Expand the exponential as a sum of rank-one matrices and apply
Cauchy--Binet. With $m=(m_1<\cdots<m_N)$ ranging over nonnegative integers,
\[
 \det(e^{t x_i x_j})=
 \sum_m\frac{t^{\sum m_j}}{\prod_j m_j!}\det(x_i^{m_j})^2.
\]
One can truncate the exponential before computing each coefficient.
Write $m_j=j-1+\nu_{N+1-j}$ for a partition $\nu$ with at most $N$ rows.
Then $\sum m_j=D+|\nu|$ and $\det(x_i^{m_j})/V(x)=s_\nu(x)$. The row of
length $\nu_i$ contributes
\[
 \frac{(N-i)!}{(N-i+\nu_i)!}=\prod_{j=1}^{\nu_i}\frac1{N+j-i}
\]
to the quotient $\prod_j (j-1)!/m_j!$. This proves the expansion and removes
the apparent singularity.

Each $s_\nu$ with $|\nu|=r$ is a polynomial in the power sums, homogeneous of
degree $r$ if $p_j$ has weight $j$. At odd weight $k$, each monomial has an
odd-index factor. The vanishing assumptions leave only a multiple of $p_k$.
By the formula of Frobenius its coefficient is $1/k$ times the value of the
irreducible character $\nu$ of the symmetric group at a $k$-cycle. This value
is $\pm1$ for a hook and zero otherwise \cite[Section 7.17]{St}. The hook with
$a+1$ rows, $0\le a<k$, has the contents $-a,\ldots,k-1-a$. Therefore
\[
 c_{N,k}=\frac1{k^2}\sum_{a=0}^{k-1}\frac1{(N-a)(N-a+1)\cdots(N-a+k-1)}.
\]
Every term is positive since $k\le N$. The sum telescopes because
\[
 \frac{k-1}{u(u+1)\cdots(u+k-1)}
 =\frac1{u\cdots(u+k-2)}-\frac1{(u+1)\cdots(u+k-1)}. \qedhere
\]
\end{proof}

\sect{Reflected sums}
\begin{proof}[Proof of Theorem~\ref{main}]
The sets $A$ and $-A$ are different because $P_k\ne0$, but their power sums
agree below $k$. By Newton's identities two sets of $n$ numbers with equal
power sums through degree $n$ coincide, so $n\ge k$. In particular
$k\le N$.

The two tuples are the sorted sets $X_\pm=A\pm bA$. Within each set the sums
are distinct, since a change of $c$ changes $bc$ by at least $b$, exceeding
the diameter of $A$. Each set has $N=n^2$ entries and sum zero, as $P_1=0$.
Both therefore define colours.

The reflected direct-sum construction for homometry
\cite[Proposition 1.1]{AL} works here by swapping $c$ and $c'$ in
$(a-a')+b(c-c')$. It preserves the full distribution of differences,
so $G(X_+)=G(X_-)$ and the quantum dimensions agree.
On the other hand,
\[
 p_j(X_\pm)=\sum_{r=0}^j \binom{j}{r}(\pm b)^r P_r P_{j-r}.
\]
For $j<k$ the odd $r$ terms vanish, and for odd $j<k$ every term
vanishes. At $j=k$ only the endpoints remain, giving
\[
 p_k(X_\pm)=n(1\pm b^k)P_k,\qquad
 p_k(X_+)^2-p_k(X_-)^2=4n^2 b^k P_k^2>0.
\]
By Lemma~\ref{odd} the functions $F_{X_\pm}$ agree below $t^k$ and
\begin{equation}\label{gap}
 [t^k](F_{X_+}-F_{X_-})=4n^2b^kP_k^2\,c_{N,k}>0.
\end{equation}
Substitution into~\eqref{Hopf} gives
\[
 \HH_x(e^t)=\left(\frac{V(x)}{V(\rho)}\right)^2\frac{F_x(t)}{F_\rho(t)}.
\]
The Vandermonde factors agree for the two colours, and $F_\rho(0)=1$.
This proves the same order of separation for the link invariants.
\end{proof}

It remains to find suitable sets $A$. Equality of the power sums of $A$ and
$-A$ below $k$ is the symmetric case of the Prouhet--Tarry--Escott problem.
The standard counting argument for that problem controls the size.

\begin{proof}[Proof of Theorem~\ref{rank}]
Let $r=\lceil d/2\rceil$, so that $1,3,\ldots,2r-1$ are the odd numbers up to
$d$, with sum $r^2$. Put $m=r^2+1$ and consider the $m$-element subsets of
$\{1,\ldots,M\}$. There are at least $(M/m)^m$ of them. The sums of their
$j$th powers for $j=1,3,\ldots,2r-1$ take at most
$\prod_j mM^j=m^rM^{r^2}$ values. For $M>m^{m+r}$ two different subsets $B$
and $C$ therefore have the same sums. Let $A=B\cup(-C)$, a set of $2m$
nonzero integers. Its odd moments through degree $d$ vanish. Since $B\ne C$
we have $A\ne-A$, so not every odd moment of $A$ vanishes. Let $k>d$ be the
least odd number with $P_k\ne0$. Theorem~\ref{main} applies with
$N=(2m)^2=4(r^2+1)^2$.

For $d=2,4,6,8$ and $k=d+1$ the sets
\begin{gather*}
 \{-3,1,2\},\qquad \{-8,-7,1,5,9\},\qquad \{-51,-33,-24,7,13,38,50\},\\
 \{-99,-75,-69,-16,-13,34,58,82,98\}
\end{gather*}
have $k$ elements, vanishing odd moments below $k$, and
$P_k=-18$, $12600$, $-48886437600$, $-15198412650220800$, respectively.
The last two are the centred forms of solutions of Escott and Letac, listed
in \cite{PTE}.
\end{proof}

By the inequality $n\ge k$ these four sets are as small as the method allows.

\paragraph{An explicit family for every degree.}
Let $s(i)$ count the ones in the binary expansion of $i$ and put $M=2^k$. Use
the centred half of the Prouhet--Thue--Morse partition
\cite[Section 5.1]{AS}
\[
 A=\{2i-(M-1):0\le i<M,\ s(i)\text{ even}\},\qquad n=|A|=2^{k-1}.
\]
Since $k$ is odd, complementing all $k$ bits takes this half to its
negative. Hence
\begin{align*}
 \sum_{a\in A}(e^{at}-e^{-at})
 &= e^{-(M-1)t}\prod_{r=0}^{k-1}(1-e^{2^{r+1}t})\\
 &=(-1)^k2^{k(k+1)/2}t^k+O(t^{k+1}).
\end{align*}
Thus $P_j=0$ for odd $j<k$, whereas $2P_k=(-1)^kk!\,2^{k(k+1)/2}$. The rank
is now $N=4^{k-1}$. Distinct elements of $A$ differ by at least two, so
$b\ge M$ is enough for Theorem~\ref{main}.

For $k=3$ this gives $A=\{-7,-1,3,5\}$ with $P_3=-192$. With $b=8$ the
resulting two sets of size 16 have the same 120 positive differences with
multiplicity, and~\eqref{gap} equals $536870912/5355$. The three-element set
$\{-3,1,2\}$ with $b=6$ gives two colours of $\mathfrak{sl}_9$ and the value
$472392/385$.

\sect{Small examples for degree four}\label{small}
For homometric sets the even moments come free. Expanding
$\sum_{i,j}(x_i-x_j)^{2m}$, which depends only on $G(x)$, expresses
$2Np_{2m}(x)$ through the $p_j(x)$ with $j<2m$. The first moment that differs
therefore has odd degree, and two colours with $G(x)=G(y)$ and
$p_3(x)=p_3(y)$ agree on the ordinary data through degree four. One can then
obtain smaller witnesses without requiring $p_3$ to vanish.

\paragraph{Nine entries.}
Consider the sum-zero sets
\begin{align*}
 x&=(-15,-14,-12,-9,4,5,11,13,17),\\
 y&=(-16,-15,-9,-7,-3,10,11,13,16).
\end{align*}
Their gap multiplicities in order from 1 through 32 are
\[
 (2,2,2,1,1,3,1,1,1,0,0,1,2,1,0,1,1,1,2,2,0,1,1,0,2,2,1,1,1,0,1,1)
\]
in both cases. Both have $p_2=1266$, $p_3=54$ and $p_4=243942$, while
$p_5(x)=351270$ and $p_5(y)=-203130$. If $p_1=0$, then the Schur polynomials
of the hooks $(5)$, $(4,1)$, $(3,1,1)$, $(2,1,1,1)$ and $(1^5)$ are,
in this order,
\[
 \tfrac{p_5}5+\tfrac{p_2p_3}6,\quad -\tfrac{p_5}5-\tfrac{p_2p_3}6,\quad
 \tfrac{p_5}5,\quad -\tfrac{p_5}5+\tfrac{p_2p_3}6,\quad
 \tfrac{p_5}5-\tfrac{p_2p_3}6,
\]
and the other two Schur polynomials of degree five do not involve $p_5$.
Lemma~\ref{odd} with $N=9$ gives
\[
 [t^5](F_x-F_y)=\tfrac{43}{8008000}\bigl(p_5(x)^2-p_5(y)^2\bigr)
 -\tfrac{79}{14414400}\,p_2p_3\bigl(p_5(x)-p_5(y)\bigr)=233280.
\]
As $V(x)=V(y)$, the Hopf values differ, and first at $t^5$. Hence the
cutoff four already fails for $\mathfrak{sl}_9$, even with the full quantum
dimension supplied.

A computer search over all sets of integers found no pair with $G(x)=G(y)$,
$x\ne\pm y$ and $p_3(x)=\pm p_3(y)$ among sets of at most seven entries and
diameter at most 63, eight entries and diameter at most 41, or nine entries
and diameter at most 30. The pair above has diameter 32. We do not know
whether fewer than nine entries suffice.

\paragraph{Ten entries.}
Before centring, let
\begin{align*}
 X&=(0,1,8,10,11,13,18,23,25,27),\\
 Y&=(1,2,3,11,13,15,18,20,25,28).
\end{align*}
Their first four power sums are $136,2662,58348,1364182$ in both cases, and
their gap multiplicities in order from 1 through 27 are
\[
 (2,4,2,1,3,0,3,2,2,4,1,3,2,2,2,1,3,1,1,0,0,1,1,1,1,1,1).
\]
This pair has a certificate by integer arithmetic alone. For either list $Z$
with sum $s$, the numerator in~\eqref{Hopf} after centring equals
$q^{-s^2/10}\det(q^{Z_i Z_j})$, by expanding over permutations.
At $q=12$ the two integer determinants have residues 0 and 26 modulo 31, so
they differ. The successive diagonal pivots modulo 31, with no row exchanges,
are
\begin{align*}
 X&:\quad 1,11,24,5,23,11,25,6,6,0,\\
 Y&:\quad 12,5,15,24,14,19,16,18,4,16 .
\end{align*}
Only the uncentred numerators are reduced modulo 31. The common factors
in~\eqref{Hopf} are evaluated over the reals, where they are nonzero.

\sect{What changes for quantum Casimirs?}\label{quantum}
For $\mathfrak{sl}_2$ put $q=v^2$, and write $[r]_v=(v^r-v^{-r})/(v-v^{-1})$.
At classical dimension $m\ge1$, formulas~\eqref{dim} and~\eqref{Hopf}
give $[m]_v$ and $[m^2]_v$. In \cite[(2.6)--(2.7)]{BKL} write $v$
for the quantum group parameter. The generic quantum centre is
generated by the rescaled Casimir
\[
 (v-v^{-1})^2 c=(v-v^{-1})^2 FE+vK+v^{-1}K^{-1}.
\]
On the highest weight vector $E$ acts by zero and $K$ by $v^{m-1}$.
The central eigenvalue is therefore $v^m+v^{-m}$.
At a fixed real $v>1$ any polynomial in this eigenvalue, $[m]_v$ and
even $m$ grows at most as $O(m^a v^{bm})$ for fixed $a,b$.
But $[m^2]_v\ge v^{m^2-1}$. Thus no fixed polynomial works uniformly in
the colour, even with rational functions of $v$ as coefficients, since
one may specialize away from their poles. In contrast, an unrestricted
function of $v^m+v^{-m}$ alone can recover any sequence in $m$ by
injectivity on the positive integers. The same happens in every rank. The
central element obtained from the quantum trace in the vector representation
acts by $\sum_i q^{x_i}$, up to normalization. As a function of $q$ this one
eigenvalue determines $x$, hence every invariant of the colour. A degree
bound is thus a real restriction for ordinary Casimirs, whereas for quantum
Casimirs it is one only if the allowed expressions are restricted as well.

\section*{Provenance and verification}
The ten-entry example and the rank-one argument appeared in \cite{PR}, with a
Lean proof of the integer data, of singularity versus invertibility modulo 31,
and of the rank-one growth and decoding assertions for $v\ge2$. A separate
Lean development \cite{Archive} checks the rest of the argument in terms of
the coordinates and formal series. For Theorem~\ref{main} it proves the bound
$n\ge k$, the equality of the power sums and of the Weyl dimension products,
and the first separation of the formal quotient of Schur series. It proves
Theorem~\ref{rank} in the same sense, with the four listed sets and the lower
bound $N\ge d+1$, and treats the explicit family with $b=2^{k+1}$. For the
nine-entry pair it also computes the value $233280$. Three steps remain paper
arguments: identifying the series with exponential determinants, interpreting
the formulas via representation theory, and the closed form of $c_{N,k}$, of
which Lean proves only the positivity.

As a separate check, two exact programs computed the coefficients of the
normalized determinants. One uses Jacobi--Trudi determinants and the
factorial weights in the proof of Lemma~\ref{odd}. The other reduces each
power column modulo $\prod_i(z-x_i)$ in the Vandermonde basis. They agree
with each other and with~\eqref{gap} for the explicit family with $k=3,5,7$
and $b=2^k,2^k+1$, and for the first three sets in the proof of
Theorem~\ref{rank}. The first program also confirms~\eqref{gap} for the
fourth set. Both give $233280$ for the nine-entry pair and
$[t^5](F_X-F_Y)=-351060/13$ for the centred ten-entry lists, with agreement
through degree four. The archive \cite{Archive} contains these programs and the
search in Section~\ref{small} with their recorded output.

OpenAI Codex wrote the first version of the text and of the Lean development,
developed the extension to arbitrary cutoffs and assisted with source
searches and arithmetic checks. Anthropic's Claude Opus 5.6
contributed the general form of Theorem~\ref{main},
Theorem~\ref{rank}, the constant in Lemma~\ref{odd}, the nine-entry example,
the search, and the Lean proofs of both theorems and of that example.

\end{document}